\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Dobbins-Lee Q4.5: 12-pt 3-interior non-realizable order type},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 52C40, 52C30, 05B35, 68V15},
  pdfkeywords={abstract order types, oriented matroids, realizability, final polynomials, Lean}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{agree}{219}{%
  \ifstrequal{#1}{agreement}{219 of 220}{%
  \ifstrequal{#1}{b2_bad}{0}{%
  \ifstrequal{#1}{b2_classes}{145{,}200}{%
  \ifstrequal{#1}{b2_orbit}{12}{%
  \ifstrequal{#1}{basis_pairs}{1{,}742{,}400}{%
  \ifstrequal{#1}{cert_lines}{31}{%
  \ifstrequal{#1}{circuit_bad}{0}{%
  \ifstrequal{#1}{circuit_checks}{495}{%
  \ifstrequal{#1}{coordinates}{$0\colon(4,0)$, $1\colon(7,0)$, $2\colon(10,1)$, $3\colon(11,6)$, $4\colon(11,10)$, $5\colon(2,10)$, $6\colon(1,8)$, $7\colon(0,4)$, $8\colon(1,1)$, $9\colon(8,3)$, $10\colon(5,5)$, $11\colon(2,5)$}{%
  \ifstrequal{#1}{count_first}{33}{%
  \ifstrequal{#1}{count_last}{33}{%
  \ifstrequal{#1}{count_middle}{51}{%
  \ifstrequal{#1}{covectors}{531}{%
  \ifstrequal{#1}{degree}{62}{%
  \ifstrequal{#1}{det}{6}{%
  \ifstrequal{#1}{distinct}{60}{%
  \ifstrequal{#1}{double_triples}{$(0,9,11)$ and $(4,6,11)$}{%
  \ifstrequal{#1}{doubles}{2}{%
  \ifstrequal{#1}{failed_lines}{2, 16, 17, 26 and 31}{%
  \ifstrequal{#1}{failing}{5}{%
  \ifstrequal{#1}{flip}{(9,10,11)}{%
  \ifstrequal{#1}{flip_sign}{-1}{%
  \ifstrequal{#1}{gp_bad}{0}{%
  \ifstrequal{#1}{gp_checks}{3960}{%
  \ifstrequal{#1}{hull_count}{9}{%
  \ifstrequal{#1}{hull_last}{8}{%
  \ifstrequal{#1}{inside_first}{9}{%
  \ifstrequal{#1}{inside_last}{11}{%
  \ifstrequal{#1}{inside_middle}{10}{%
  \ifstrequal{#1}{interior_count}{3}{%
  \ifstrequal{#1}{labels}{12}{%
  \ifstrequal{#1}{minus_list}{$(0,3,9)$, $(0,4,9)$, $(0,5,9)$, $(0,5,10)$, $(0,6,9)$, $(0,6,10)$, $(0,7,9)$, $(0,7,10)$, $(0,7,11)$, $(0,8,9)$, $(0,8,10)$, $(0,8,11)$, $(1,5,9)$, $(1,5,10)$, $(1,6,9)$, $(1,6,10)$, $(1,7,9)$, $(1,7,10)$, $(1,7,11)$, $(1,8,9)$, $(1,8,10)$, $(1,8,11)$, $(2,6,9)$, $(2,6,10)$, $(2,7,9)$, $(2,7,10)$, $(2,7,11)$, $(2,8,9)$, $(2,8,10)$, $(2,8,11)$, $(3,7,10)$, $(3,7,11)$, $(3,8,10)$, $(3,8,11)$, $(3,9,10)$, $(3,9,11)$, $(3,10,11)$, $(4,8,10)$, $(4,8,11)$, $(4,9,10)$, $(4,9,11)$, $(4,10,11)$, $(5,9,10)$, $(5,9,11)$, $(5,10,11)$, $(6,9,10)$, $(6,9,11)$, $(6,10,11)$, $(9,10,11)$}{%
  \ifstrequal{#1}{multiplicity}{1}{%
  \ifstrequal{#1}{negative}{49}{%
  \ifstrequal{#1}{positive}{171}{%
  \ifstrequal{#1}{singles}{58}{%
  \ifstrequal{#1}{triangle_first}{(0,1,3)}{%
  \ifstrequal{#1}{triangle_last}{(0,4,7)}{%
  \ifstrequal{#1}{triangle_middle}{(0,2,5)}{%
  \ifstrequal{#1}{triples}{220}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{agree}{two hundred nineteen}{%
  \ifstrequal{#1}{b2_bad}{zero}{%
  \ifstrequal{#1}{b2_classes}{one hundred forty-five thousand two hundred}{%
  \ifstrequal{#1}{b2_orbit}{twelve}{%
  \ifstrequal{#1}{cert_lines}{thirty-one}{%
  \ifstrequal{#1}{circuit_bad}{zero}{%
  \ifstrequal{#1}{circuit_checks}{four hundred ninety-five}{%
  \ifstrequal{#1}{count_first}{thirty-three}{%
  \ifstrequal{#1}{count_last}{thirty-three}{%
  \ifstrequal{#1}{count_middle}{fifty-one}{%
  \ifstrequal{#1}{covectors}{five hundred thirty-one}{%
  \ifstrequal{#1}{degree}{sixty-two}{%
  \ifstrequal{#1}{det}{six}{%
  \ifstrequal{#1}{distinct}{sixty}{%
  \ifstrequal{#1}{doubles}{two}{%
  \ifstrequal{#1}{failing}{five}{%
  \ifstrequal{#1}{flip_sign}{minus one}{%
  \ifstrequal{#1}{gp_bad}{zero}{%
  \ifstrequal{#1}{gp_checks}{three thousand nine hundred sixty}{%
  \ifstrequal{#1}{hull_count}{nine}{%
  \ifstrequal{#1}{hull_last}{eight}{%
  \ifstrequal{#1}{inside_first}{nine}{%
  \ifstrequal{#1}{inside_last}{eleven}{%
  \ifstrequal{#1}{inside_middle}{ten}{%
  \ifstrequal{#1}{interior_count}{three}{%
  \ifstrequal{#1}{labels}{twelve}{%
  \ifstrequal{#1}{multiplicity}{one}{%
  \ifstrequal{#1}{negative}{forty-nine}{%
  \ifstrequal{#1}{positive}{one hundred seventy-one}{%
  \ifstrequal{#1}{singles}{fifty-eight}{%
  \ifstrequal{#1}{triples}{two hundred twenty}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{agreement}{219 of 220}{%
  \textbf{[MISSING RATIO: #1]}}%
}
\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{cert_rows_a}{%
1 & 7 & $(0,1,3,5)$ & \texttt{+{-}+} & $t_1$ & $t_2$ \\
2 & 9 & $(0,1,10,11)$ & \texttt{{-}{-}+} & $t_2$ & $t_1$ \\
3 & 2 & $(0,3,4,8)$ & \texttt{{-}+{-}} & $t_1$ & $t_0$ \\
4 & 0 & $(2,3,6,9)$ & \texttt{{-}++} & $t_0$ & $t_2$ \\
5 & 0 & $(2,4,8,10)$ & \texttt{{-}{-}+} & $t_2$ & $t_0$ \\
6 & 7 & $(0,2,5,6)$ & \texttt{+{-}+} & $t_1$ & $t_2$ \\
7 & 2 & $(0,5,9,11)$ & \texttt{{-}+{-}} & $t_1$ & $t_0$ \\
8 & 5 & $(0,2,9,11)$ & \texttt{{-}++} & $t_0$ & $t_1$ \\
9 & 10 & $(0,2,6,9)$ & \texttt{{-}+{-}} & $t_1$ & $t_0$ \\
10 & 0 & $(3,5,6,9)$ & \texttt{{-}+{-}} & $t_1$ & $t_0$ \\
11 & 3 & $(0,5,7,9)$ & \texttt{{-}++} & $t_0$ & $t_1$ \\
  }{%
  \ifstrequal{#1}{cert_rows_b}{%
12 & 6 & $(0,4,7,11)$ & \texttt{+{-}+} & $t_1$ & $t_0$ \\
13 & 11 & $(0,4,6,9)$ & \texttt{{-}++} & $t_0$ & $t_2$ \\
14 & 0 & $(4,6,10,11)$ & \texttt{+{-}{-}} & $t_0$ & $t_2$ \\
15 & 8 & $(0,4,10,11)$ & \texttt{+{-}+} & $t_1$ & $t_0$ \\
16 & 11 & $(0,5,9,10)$ & \texttt{{-}+{-}} & $t_1$ & $t_2$ \\
17 & 9 & $(0,8,10,11)$ & \texttt{+{-}+} & $t_1$ & $t_2$ \\
18 & 1 & $(3,5,7,10)$ & \texttt{{-}++} & $t_0$ & $t_2$ \\
19 & 1 & $(3,5,9,10)$ & \texttt{++{-}} & $t_2$ & $t_0$ \\
20 & 7 & $(1,3,9,10)$ & \texttt{+{-}{-}} & $t_0$ & $t_2$ \\
21 & 9 & $(1,4,5,11)$ & \texttt{++{-}} & $t_2$ & $t_1$ \\
22 & 9 & $(2,3,4,5)$ & \texttt{+{-}+} & $t_1$ & $t_0$ \\
  }{%
  \ifstrequal{#1}{cert_rows_c}{%
23 & 2 & $(3,4,7,8)$ & \texttt{+{-}+} & $t_1$ & $t_2$ \\
24 & 2 & $(3,4,7,9)$ & \texttt{{-}{-}+} & $t_2$ & $t_1$ \\
25 & 7 & $(2,3,5,6)$ & \texttt{+{-}+} & $t_1$ & $t_2$ \\
26 & 9 & $(2,6,10,11)$ & \texttt{++{-}} & $t_2$ & $t_1$ \\
27 & 7 & $(3,4,5,6)$ & \texttt{+{-}+} & $t_1$ & $t_2$ \\
28 & 4 & $(5,6,7,11)$ & \texttt{+{-}+} & $t_1$ & $t_2$ \\
29 & 11 & $(4,5,8,10)$ & \texttt{+{-}{-}} & $t_0$ & $t_1$ \\
30 & 11 & $(4,6,7,9)$ & \texttt{++{-}} & $t_2$ & $t_0$ \\
31 & 9 & $(7,8,10,11)$ & \texttt{{-}{-}+} & $t_2$ & $t_1$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}}%
}

\title[Dobbins-Lee Q4.5]{Dobbins-Lee Q4.5: 12-pt 3-interior non-realizable order type}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 29, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/dobbins-lee-order-type-three-interior}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-02-000007, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
A simple abstract order type with exactly 3 interior points can fail to have a planar realization, answering Question 4.5 of Dobbins and Lee. We give a sign table on 12 labels and prove that it defines a simple abstract order type. Hull edges, isolating covectors and enclosing triangles give the same 9 extreme and 3 interior labels. No configuration of real points realizes the table. Each of 31 Grassmann--Plücker inequalities compares two products of absolute determinants. Multiplying the inequalities counts every determinant equally often on both sides and gives $M>M$. Reversing the orientation of the interior triple gives a realizable order type. Explicit integer coordinates agree with the original table on 219 of its 220 sorted triples. An example announced by Scheucher is reported in a survey to admit no biquadratic final polynomial. Its interior-point count is unspecified, and we claim neither priority nor minimality. Archive and companion page: \url{https://mathdiscoveries.org/results/dobbins-lee-order-type-three-interior}.
\end{abstract}

\maketitle

\section{The realization question}\label{sec:intro}

The orientation of an ordered triple of planar points records whether it
turns left or right. An abstract order type specifies these turns by sign
axioms. Dobbins and Lee proved that every simple abstract order type with
at most two interior points has a realization with its extreme points on a
circle. Ringel's example has four interior points and has no planar
realization. Question~4.5 asks whether every simple abstract order type
with three interior points is realizable \cite[Section~4.3]{dobbinslee2024}.
We use the numbering of the authors' arXiv version.

Our counterexample is the alternating extension $\chi_\star$ of the sign
table in Section~\ref{sec:defs}. First, the hull cycle and enclosing triangles identify its interior
labels. Second, the signs force every strict inequality in
Table~\ref{tab:cert}. Their left and right sides multiply to the same
monomial, ruling out a realization.

\begin{highlightbox}
\begin{theorem}[A simple abstract order type]\label{thm:saot}
The sign function $\chi_{\star}$ is a simple abstract order type on the labels $\{0,\dots,\val{inside_last}\}$:
it is alternating, nonzero on every triple of distinct labels, satisfies the
three-term Grassmann--Plücker condition, the general four-term
Grassmann--Plücker condition, the chirotope exchange axiom (B2) of rank three and
circuit acyclicity on all four-element subsets, and has the all-plus sign vector as a
covector.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Exactly \val{interior_count} interior points]\label{thm:interior}
For every label $p$ of $\chi_{\star}$, $p$ is hull-extreme if and only if
$p<\val{inside_first}$, $p$ is covector-extreme if and only if $p<\val{inside_first}$, and $p$ is
triangle-interior if and only if $p\ge \val{inside_first}$. Hence, under each of the three
definitions, $\chi_{\star}$ has exactly \val{hull_count} extreme points ($0$ through $\val{hull_last}$) and
exactly \val{interior_count} interior points ($\val{inside_first}$, $\val{inside_middle}$ and $\val{inside_last}$).
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Non-realizability]\label{thm:nonreal}
No point configuration in $\mathbb{R}^2$ realizes $\chi_{\star}$.
\end{theorem}
\end{highlightbox}

\begin{corollary}[The mirror image]\label{cor:mirror}
No point configuration in $\mathbb{R}^2$ realizes $-\chi_{\star}$.
\end{corollary}

\begin{highlightbox}
\begin{theorem}[Answer to Question 4.5]\label{thm:q45}
It is false that every simple abstract order type with exactly \val{interior_count} interior
points is realizable in $\mathbb{R}^2$, with ``interior'' taken in each of the
three senses of Theorem~\ref{thm:interior} (triangle containment, absence of a
hull edge, absence of an isolating covector).
\end{theorem}
\end{highlightbox}

A search for integer realizations and final polynomials supplied the
candidate in Figure~\ref{fig:arch}. The proofs below use only the sign
table, the bracket inequalities and the coordinates of a neighbouring type.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{figures/discovery_architecture.png}
\caption{The search produced a sign table and a certificate. The right
column shows how to check them independently of the search.}
\label{fig:arch}
\end{figure}

\section{Signs, covectors and the example}\label{sec:defs}

Write $[pqr]=\det(q-p,r-p)$. A configuration $P$ realizes $\chi$ if
$\operatorname{sgn}[P_aP_bP_c]=\chi(a,b,c)$ for every ordered triple.
A simple abstract order type is a uniform acyclic chirotope of rank
three \cite{handbook2017ch6}. We specify the axioms used here. In
this paper's public repository, \texttt{Verify.lean} queries the axioms
of 48 theorems and lemmas, and \texttt{axioms.out} records the answers.

An alternating sign function vanishes on repetitions and changes sign under
each transposition. Simplicity requires a sign in $\{\pm1\}$ on distinct
arguments. At a pivot $x$ put $[ab]_x=\chi(x,a,b)$ and form
\[
 T_0=[ab]_x[cd]_x,\quad T_1=-[ac]_x[bd]_x,\quad
 T_2=[ad]_x[bc]_x .
\]
For distinct $x,a,b,c,d$ the three-term condition requires both signs
among the $T_i$. For a list $X=(x_1,\ldots,x_4)$ let $D_i$ be
$(-1)^{i-1}\chi(X_{\hat\imath})$, where $X_{\hat\imath}$ deletes
position $i$ without reordering. The general Grassmann--Plücker condition requires the
$D_i\chi(x_i,y_1,y_2)$ to vanish together or include both signs, even
when labels repeat. Circuit acyclicity requires both signs among the
$D_i$ for distinct $x_i$.

For ordered bases $U,V$ the exchange axiom (B2) says that exchanging
the first entry of $U$ with some entry of $V$, in place, preserves
$\chi(U)\chi(V)$. This is the uniform sign form of the implication in
\cite[Definition~2.1, arXiv version]{fukudamiyatamoriyama2010}:
swapping the last two entries of $U$ reverses the base product and every
exchange product.

The cocircuits are the vectors $C_{pq}(r)=\chi(p,q,r)$ for $p\ne q$.
Starting from zero, compose these vectors by taking the first nonzero
entry at each label to obtain the covectors. We also require the all-plus
covector. A label $p$ is \emph{covector-extreme} if some covector is
negative at $p$ and positive elsewhere, and \emph{hull-extreme} if some
$C_{pq}$ is positive off $\{p,q\}$. It is \emph{triangle-interior} if
some distinct $a,b,c$ different from $p$ satisfy
$\chi(a,b,p)=\chi(b,c,p)=\chi(c,a,p)=\chi(a,b,c)$. For planar point sets
these tests describe isolation by a line, an outgoing hull edge and
strict triangle containment, respectively.

Define $\chi_\star$ by alternation from its values on increasing
triples. These are positive except at the following triples.
{\raggedright \val{minus_list}.\par}

\begin{proposition}[The sign table]\label{prop:string}
Restricting $\chi_{\star}$ to all \val{triples} sorted triples $0\le a<b<c<\val{labels}$ in
lexicographic order reproduces, character for character, the \val{triples}-character
Lean string \texttt{u0095Str}.
\end{proposition}

\begin{proof}
Reading off the signs in lexicographic order gives the second field of
\texttt{data/\allowbreak{}signs.\allowbreak{}str}. Comparison with the literal \texttt{u0095Str}
gives equality at every position.
\end{proof}

\section{Proofs}\label{sec:proofs}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Certificate for $\chi_\star$. Each row gives the signs of
$(T_0,T_1,T_2)$ and selects a strict comparison
$|t_{\rm big}|>|t_{\rm small}|$ of multiplicity \val{multiplicity}.}
\label{tab:cert}
\footnotesize\setlength{\tabcolsep}{2pt}
\begin{tabular}[t]{@{}rrlccc@{}}
\toprule
row & $x$ & $(a,b,c,d)$ & signs & big & small \\
\midrule
\valtable{cert_rows_a}
\bottomrule
\end{tabular}
\hfill
\begin{tabular}[t]{@{}rrlccc@{}}
\toprule
row & $x$ & $(a,b,c,d)$ & signs & big & small \\
\midrule
\valtable{cert_rows_b}
\bottomrule
\end{tabular}
\hfill
\begin{tabular}[t]{@{}rrlccc@{}}
\toprule
row & $x$ & $(a,b,c,d)$ & signs & big & small \\
\midrule
\valtable{cert_rows_c}
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Determinant identity]\label{lem:gpdet}
For all $x,a,b,c,d\in\mathbb{R}^2$,
\[
[xab][xcd]-[xac][xbd]+[xad][xbc]=0 .
\]
\end{lemma}

\begin{proof}
Translate $x$ to the origin and expand $[xpq]=p_1q_2-p_2q_1$.
Each monomial occurs twice with opposite coefficients.
\end{proof}

\begin{lemma}[Three terms imply four terms]\label{lem:gp4}
For every $n$ and every alternating, simple sign function $\chi$ on $n$
labels, if $\chi$ satisfies the three-term Grassmann--Plücker condition, then
it satisfies the general four-term Grassmann--Plücker condition on all
six-tuples of labels.
\end{lemma}

\begin{proof}
Permuting $X$ permutes the four products and multiplies them by the
parity of the permutation. Swapping $y_1,y_2$ negates them all. If
$y_1=y_2$, they vanish. If two entries of $X$ coincide, put them first:
deleting either gives opposite signed products, and the other deletions
retain the repetition. This also covers further repetitions.

Now take distinct $x_i$ and distinct $y_j$. If both $y_j$ occur in $X$,
put them first in that order. The first two products vanish and the
last two are opposite, by cyclic invariance of $\chi$. For a single
overlap put $y_1=x_1$. The first product vanishes. Moving $x_1$ to the
front of each bracket in the other products gives the three-term signs
at $x_1$ on $(x_2,x_3,x_4,y_2)$ up to order and a common sign.

In the disjoint case suppose all four products have one sign. Multiply
each bracket by the product of the weights of its labels, with weight
$\chi(x_i,y_1,y_2)$ at $x_i$ and $+1$ elsewhere. Each relation acquires
a common factor, so we may assume $\chi(x_i,y_1,y_2)=1$. Direct an edge
$u\to v$ among the $x_i$ when $\chi(y_1,u,v)=1$. At $y_1$ on
$(y_2,u,v,w)$ the three terms have the signs of the directed pairs
$(v,w),(w,u),(u,v)$. A directed triangle would make all three equal.
The tournament is therefore transitive: $u\to v\to w$ forces $u\to w$.
Its finite total order has a source $p$ beating every other vertex.

Reorder $X$ as $(p,a,b,c)$. Its deletion signs are equal since the
second bracket in each product is positive. In particular
$-\chi(p,b,c)=\chi(p,a,c)=-\chi(p,a,b)$. At pivot $p$ on
$(y_1,a,b,c)$ the factors $\chi(p,y_1,u)$ are all negative since $p$
beats each $u$. The middle minus now makes the three terms equal in
sign, a contradiction.
\end{proof}

\begin{lemma}[Three terms imply exchange]\label{lem:b2}
For every $n$ and every alternating, simple sign function $\chi$ on $n$
labels, if $\chi$ satisfies the three-term Grassmann--Plücker condition, then
it satisfies the exchange axiom (B2) on all ordered pairs of triples.
\end{lemma}

\begin{proof}
Given $\chi(x_1,x_2,x_3)\chi(y_1,y_2,y_3)\neq0$, apply
Lemma~\ref{lem:gp4} to $(x_1,y_1,y_2,y_3)$ and $(x_2,x_3)$. The first product
is $\chi(y_1,y_2,y_3)\chi(x_1,x_2,x_3)\ne0$, and by alternation the other three
are the negatives of the three exchange products. Not all nonzero products
share the sign of the first, so one exchange product equals it.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:saot}]
Alternation and simplicity follow from the table. For each pivot, checking
the three products on each increasing quadruple gives \val{gp_checks}
tests with \val{gp_bad} failures. Permuting a quadruple permutes the terms
up to a common sign. The deletion signs contain both signs on each of the
\val{circuit_checks} increasing quadruples. The same checks are proved by
finite reduction in Lean. Lemmas~\ref{lem:gp4} and~\ref{lem:b2} give the
remaining sign axioms. For $p=0$, $q=1$ and $h=\val{hull_last}$, the table gives the all-plus
covector $C_{pq}\circ C_{hp}\circ C_{qh}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:interior}]
For $p$ on the cycle $0,1,\ldots,\val{hull_last},0$, let $q$ follow $p$
and $q'$ precede it. The table gives $C_{pq}$ and $C_{q'p}$ positive
off their endpoints, so $p$ is hull-extreme. Their composition is positive
except for its zero at $p$. Since $\chi(q',q,p)=-1$, appending $C_{q'q}$
isolates $p$.

Suppose a hull edge $pq$ and an enclosing triangle $abc$ exist at the
same label $p$. Write $s=\chi(a,b,c)$. If $q\in\{a,b,c\}$, cycle the
vertices so $q=a$. Then $s=\chi(a,b,p)=\chi(p,a,b)=1$, while
$s=\chi(c,a,p)=-\chi(p,a,c)=-1$. If $q\notin\{a,b,c\}$, the
three terms at $p$ on $(q,a,b,c)$ have signs
$\chi(p,b,c),-\chi(p,a,c),\chi(p,a,b)$, all equal to $s$.
Both cases are impossible.

The table gives enclosing triangles $\val{triangle_first}$,
$\val{triangle_middle}$ and $\val{triangle_last}$ for
$\val{inside_first}$, $\val{inside_middle}$ and $\val{inside_last}$,
respectively. To rule out an isolating covector, take any enclosing
triangle $abc$ of $p$. The deletion signs on $(a,b,c,p)$ are
$(s,s,s,-s)$. The four-term condition says that for any cocircuit $C_{uv}$
the entries at $(a,b,c,p)$, with the last negated, either all vanish
or include both signs. In a composition, the first cocircuit nonzero on
these labels supplies both signs, which later factors preserve. Thus an
isolating vector, which would give four positive entries after negation
at $p$, is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nonreal}]
In a realization, replace each sign $[ab]_x$ in $T_i$ by the determinant
$[xab]$ to obtain $t_i$. By Lemma~\ref{lem:gpdet} their sum vanishes.
All factors are nonzero. In each row of Table~\ref{tab:cert}, the term
marked \texttt{big} has the unique sign opposite to the others. Its
magnitude is the sum of their magnitudes, so
$|t_{\rm big}|>|t_{\rm small}|>0$.

An absolute determinant depends only on its sorted triple. The code
below counts triple multiplicities on either side, using
\texttt{collections.\allowbreak{}Counter}. Each input row in \texttt{data/\allowbreak{}certificate.\allowbreak{}bfp}
starts with the multiplicity $m$. Its last two entries select terms by
their indices starting at zero.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Checking the two products\ }},
  labelposition=topline
]
def factor_counts(rows, side):
    counts = Counter()
    for m, x, a, b, c, d, big, small in rows:
        pairs = ((a,b,c,d), (a,c,b,d), (a,d,b,c))
        p, q, r, t = pairs[(big, small)[side]]
        counts[tuple(sorted((x,p,q)))] += m
        counts[tuple(sorted((x,r,t)))] += m
    return counts
\end{Verbatim}
\end{paperbox}

For sides zero and one the counts agree. The triples \val{double_triples}
occur twice on each side and each of the other \val{singles} occurs once.
Multiplication of the \val{cert_lines} strict inequalities would therefore
give $M>M$ for the same positive monomial $M$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mirror}]
Reflection in the horizontal axis negates every determinant, so a
realization of $-\chi_\star$ would realize $\chi_\star$ after reflection.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:q45}]
By Theorems~\ref{thm:saot} and~\ref{thm:interior}, $\chi_{\star}$ is a simple
abstract order type with exactly \val{interior_count} interior points under each of the three
definitions, and by Theorem~\ref{thm:nonreal} it is not realizable.
\end{proof}

\section{The realizable neighbour}\label{sec:compute}
Reverse $\chi_\star$ on the permutations of $\val{flip}$, keeping all
other signs, and call the result $\chi'_\star$.

\begin{proposition}[A realizable neighbour]\label{prop:neighbour}
The integer points listed below realize $\chi'_{\star}$ on every ordered triple,
and $\chi'_{\star}$ is a simple abstract order type.
\end{proposition}

\begin{proposition}[A near miss for $\chi_{\star}$]\label{prop:nearmiss}
The same points agree in orientation with $\chi_{\star}$ on every ordered
triple except the permutations of $\val{flip}$. On $\val{flip}$ itself the
orientation determinant is $+\val{det}$ while $\chi_{\star}$ assigns
$\val{flip_sign}$.
\end{proposition}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/near_miss.png}
\caption{The integer realization of $\chi'_\star$. The shaded interior
triangle turns left in increasing label order. Its sign in $\chi_\star$
is negative.}
\label{fig:nearmiss}
\end{figure}

\begin{proof}[Proof of both propositions]
The coordinates by label are \val{coordinates}. Evaluating $[P_aP_bP_c]$
on increasing triples gives \val{agree} agreements with $\chi_\star$.
The sole exception is $\val{flip}$, with determinant $+\val{det}$.
Alternation extends the comparison to every ordering, and repetitions
give zero for both functions. Thus these points realize $\chi'_\star$.
They are in general position and hence define a simple abstract order
type \cite{handbook2017ch6}.
\end{proof}

The changed bracket occurs in rows \val{failed_lines} of
Table~\ref{tab:cert}. In exactly those rows the signs cease to force the
listed comparison. An independent exchange check fixes the first member
of the first basis and sorts the other two members and the second basis.
The former swap changes every product by a common sign. Reordering the
second basis permutes the exchange candidates and multiplies every
product by the permutation sign. Thus each of the \val{b2_classes}
representatives accounts for \val{b2_orbit} ordered basis pairs. The
unreduced sweep in \texttt{compute.py} checks all \val{basis_pairs}
pairs directly. The script also enumerates the \val{covectors} covectors by successive cocircuit
composition. It finds \val{count_first}, \val{count_middle} and
\val{count_last} enclosing triangles for the interior labels in increasing
order.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Dobbins\penalty5000{}Lee\penalty5000{}Order\penalty5000{}Type\penalty5000{}Three\penalty5000{}Interior} ($48$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $11$ of $11$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-02-000007. Statement audit: 11/11 exact (automated check only). Witness module (Sanity.lean via DobbinsLeeOrderTypeThreeInterior/receipt.json): 3 of 3 selected binder-inhabitation checks recorded in the committed Lean receipt (no third-party replay recorded in this build).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($26$ definitions, $11$ theorem signatures), $3$ of $3$ selected binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/dobbins-lee-order-type-three-interior}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}02-\allowbreak{}000007}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:saot}: A simple abstract order type & Lean Kernel & \texttt{Dobbins\penalty1000{}Lee\penalty1000{}Order\penalty1000{}Type\penalty1000{}Three\penalty1000{}Interior.\allowbreak{}u0095\_\allowbreak{}is\_\allowbreak{}simple\_\allowbreak{}abstract\_\allowbreak{}order\_\allowbreak{}type} \\
Theorem~\ref{thm:interior}: Exactly \val{interior_count} interior points & Lean Kernel & \texttt{Dobbins\penalty1000{}Lee\penalty1000{}Order\penalty1000{}Type\penalty1000{}Three\penalty1000{}Interior.\allowbreak{}u0095\_\allowbreak{}extreme\_\allowbreak{}and\_\allowbreak{}interior} \\
Theorem~\ref{thm:nonreal}: Non-realizability & Lean Kernel & \texttt{Dobbins\penalty1000{}Lee\penalty1000{}Order\penalty1000{}Type\penalty1000{}Three\penalty1000{}Interior.\allowbreak{}u0095\_\allowbreak{}not\_\allowbreak{}realizable} \\
Corollary~\ref{cor:mirror}: The mirror image & Lean Kernel & \texttt{Dobbins\penalty1000{}Lee\penalty1000{}Order\penalty1000{}Type\penalty1000{}Three\penalty1000{}Interior.\allowbreak{}u0095\_\allowbreak{}mirror\_\allowbreak{}not\_\allowbreak{}realizable} \\
Theorem~\ref{thm:q45}: Answer to Question 4.5 & Lean Kernel & \texttt{Dobbins\penalty1000{}Lee\penalty1000{}Order\penalty1000{}Type\penalty1000{}Three\penalty1000{}Interior.\allowbreak{}dobbins\_\allowbreak{}lee\_\allowbreak{}question\_\allowbreak{}4\_\allowbreak{}5\_\allowbreak{}false} \\
Proposition~\ref{prop:string}: The sign table & Lean Kernel & \texttt{Dobbins\penalty1000{}Lee\penalty1000{}Order\penalty1000{}Type\penalty1000{}Three\penalty1000{}Interior.\allowbreak{}u0095\penalty1000{}Chi\_\allowbreak{}matches\_\allowbreak{}str} \\
Lemma~\ref{lem:gpdet}: Determinant identity & Lean Kernel & \texttt{Dobbins\penalty1000{}Lee\penalty1000{}Order\penalty1000{}Type\penalty1000{}Three\penalty1000{}Interior.\allowbreak{}grassmann\_\allowbreak{}plucker\_\allowbreak{}det} \\
Lemma~\ref{lem:gp4}: Three terms imply four terms & Lean Kernel & \texttt{Dobbins\penalty1000{}Lee\penalty1000{}Order\penalty1000{}Type\penalty1000{}Three\penalty1000{}Interior.\allowbreak{}three\penalty1000{}Term\penalty1000{}GP\_\allowbreak{}implies\_\allowbreak{}general\penalty1000{}GP} \\
Lemma~\ref{lem:b2}: Three terms imply exchange & Lean Kernel & \texttt{Dobbins\penalty1000{}Lee\penalty1000{}Order\penalty1000{}Type\penalty1000{}Three\penalty1000{}Interior.\allowbreak{}three\penalty1000{}Term\penalty1000{}GP\_\allowbreak{}implies\_\allowbreak{}exchange\penalty1000{}B2} \\
Proposition~\ref{prop:neighbour}: A realizable neighbour & Lean Kernel & \texttt{Dobbins\penalty1000{}Lee\penalty1000{}Order\penalty1000{}Type\penalty1000{}Three\penalty1000{}Interior.\allowbreak{}near\penalty1000{}Miss\_\allowbreak{}realizes\_\allowbreak{}neighbour} \\
Proposition~\ref{prop:nearmiss}: A near miss for $\chi_{\star}$ & Lean Kernel & \texttt{Dobbins\penalty1000{}Lee\penalty1000{}Order\penalty1000{}Type\penalty1000{}Three\penalty1000{}Interior.\allowbreak{}near\penalty1000{}Miss\_\allowbreak{}agrees\_\allowbreak{}except\_\allowbreak{}9\_\allowbreak{}10\_\allowbreak{}11} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior work and open questions}\label{sec:prior}
Bokowski and Richter characterize a biquadratic final polynomial by
balanced products of bracket inequalities and give a linear program to
find their multiplicities \cite[Definition~2.2]{bokowskirichter1990}.
Table~\ref{tab:cert} supplies the multiplicities directly. For the
historical monograph of Bokowski and Sturmfels
\cite{bokowskisturmfels1989} we checked the DOI record only. Fukuda,
Moriyama and Nakayama prove that every non-Euclidean oriented matroid
admits such a polynomial \cite{fukudamoriyamanakayama2007}.

Ziegler, Anderson and Knauer report that every non-realizable uniform
rank-three oriented matroid on at most eleven elements admits a
biquadratic final polynomial \cite[Section~3.4]{omtoday2024}. They also
report Scheucher's announcement of a twelve-element example admitting
none. The certificate distinguishes $\chi_\star$ from that example.
The survey gives neither its interior count nor a primary reference for
the announcement. Whether it gives another answer to Question~4.5
remains open.

Rote counts 1,683,531 abstract types on twelve points with nine hull
vertices \cite[Table~2]{rote2025}. Aichholzer and Krasser classify
realizable types through eleven points \cite{aichholzerkrasser2005}.
Their expanded hull-size table \cite[Table~2]{aichholzerkrasser2007}
and Rote's abstract counts agree for three interior points on seven
through eleven points: 59, 570, 4,552, 33,969 and 241,522, respectively.
We have not replayed the enumerations and claim neither minimality
nor priority.

\section{Data availability, reproducibility, and use of AI}\label{sec:data}
The companion archive includes the sign string, certificate and integer
coordinates. Running \texttt{python3 compute.py} checks the signs and
factor counts and regenerates the numerical tables. The Lean proofs use
Mathlib \cite{mathlib2020}. This paper's public repository,
\url{https://github.com/mathdiscoveries/dobbins-lee-order-type-three-interior},
holds the Lean files and the record of their verification.

AI systems found the example,
proved and formalized the results, checked them and drafted the paper.
No human mathematician has yet refereed the proof.

{\raggedright

}

\end{document}